\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareUnicodeCharacter{2115}{$\mathbb{N}$}
\DeclareUnicodeCharacter{2124}{$\mathbb{Z}$}
\DeclareUnicodeCharacter{00D7}{$\times$}
\DeclareUnicodeCharacter{22A0}{$\boxtimes$}
\DeclareUnicodeCharacter{2200}{$\forall$}
\DeclareUnicodeCharacter{2211}{$\sum$}
\DeclareUnicodeCharacter{2208}{$\in$}
\DeclareUnicodeCharacter{2227}{$\wedge$}
\DeclareUnicodeCharacter{2228}{$\vee$}
\DeclareUnicodeCharacter{2203}{$\exists$}
\DeclareUnicodeCharacter{2192}{$\to$}
\DeclareUnicodeCharacter{2264}{$\le$}
\DeclareUnicodeCharacter{2260}{$\neq$}
\DeclareUnicodeCharacter{27E8}{$\langle$}
\DeclareUnicodeCharacter{27E9}{$\rangle$}
\newcommand{\ZSAxioms}{\texttt{[propext, Classical.choice, Quot.sound]}}
\newcommand{\ZSFCommit}{\texttt{b6876cd}}
\newcommand{\ZSFLines}{$4148$}

\begin{document}

\title{Exact zero-sum flow numbers for the products $P_n\times C_m\times K_p$
and $P_n\boxtimes C_m\boxtimes K_p$}
\author{Yufeng Liu\\
Hokkaido University\\
\texttt{0009-0006-8032-7848}}
\date{Version 3, 19 December 2026}

\maketitle

\begin{abstract}
Rashid, Ahmad, Hanif, Siddiqui and Naeem \cite{rashid} determined the
zero-sum flow numbers of categorical and strong products of two paths
and cycles, and left two open problems about three-factor products with
a complete graph, in each case with the same parameter $n$ in all three
factors. We prove that for all $n\ge2$, $m\ge3$ and $p\ge2$ the
categorical product $P_n\times C_m\times K_p$ has zero-sum flow number
$2$ and the strong product $P_n\boxtimes C_m\boxtimes K_p$ has zero-sum
flow number $3$. The case $n=m=p\ge3$ answers both open problems. The
categorical value $2$ comes from a $\pm1$ product labelling. For the
strong product, the lower bound $3$ comes from the odd degree $6p-1$ of
endpoint vertices; the upper bound uses a pair of closed rules on $K_p$
for $p\ge4$, and two explicit 36-entry class tables for $p=3$ and
$p=2$. The results are formalized in Lean~4 and checked by the Lean
kernel.
\end{abstract}

\section{Introduction}

We follow the definitions numbered 1.1 to 1.4 in \cite{rashid}. A
zero-sum flow on an undirected graph $G$ is an assignment of nonzero
integers to the edges such that the sum of the values of all edges
incident with each vertex is zero. It is a zero-sum $k$-flow when every
value has absolute value less than $k$ (Definition 1.1 in \cite{rashid},
stated there also through the null space of the incidence matrix as
$\sum_{u\in N(v)} f(uv)=0$). The zero-sum flow number $F(G)$ is the least
$k$ for which $G$ admits a zero-sum $k$-flow, and $F(G)=\infty$ when no
such $k$ exists (Definition 1.2 in \cite{rashid}). The categorical
product $G\times H$ has vertex set $V(G)\times V(H)$, and $(u,u')$ is
adjacent to $(v,v')$ if and only if $u$ is adjacent to $v$ in $G$ and
$u'$ is adjacent to $v'$ in $H$ (Definition 1.3 in \cite{rashid}; the
product is also called the tensor or direct product). The strong
product $G_1\boxtimes G_2$ has the same vertex set, and $(x_1,y_1)$ is
adjacent to $(x_2,y_2)$ when $x_1x_2$ is an edge of $G_1$ and $y_1=y_2$,
or $x_1=x_2$ and $y_1y_2$ is an edge of $G_2$, or $x_1x_2$ is an edge of
$G_1$ and $y_1y_2$ is an edge of $G_2$; its edge set is the union of the
edge sets of the Cartesian product and the categorical product
(Definition 1.4 in \cite{rashid}).

Rashid et al.\ \cite{rashid} close their paper with two open problems,
quoted here with the original spelling kept and marked:
\begin{quote}
Open Problem 1. Fine [sic] the exact value of the zero-sum flow number
for the categorical product of path $P_n$ and cycle $C_n$ with complete
graph $K_n$.

Open Problem 2. Fine [sic] the exact value of the zero-sum flow number
for the strong product of path $P_n$ and cycle $C_n$ with complete
graph $K_n$.
\end{quote}
Both problems use the same parameter $n$ across all three factors.
This note determines the exact values for independent parameters
$n\ge2$, $m\ge3$ and $p\ge2$.

\begin{theorem}\label{thm-main}
For all $n\ge2$, $m\ge3$ and $p\ge2$,
\[
F(P_n\times C_m\times K_p)=2,
\qquad
F(P_n\boxtimes C_m\boxtimes K_p)=3,
\]
where $\times$ and $\boxtimes$ are the categorical and strong products
of Definitions 1.3 and 1.4 in \cite{rashid}, iterated over the three
factors.
\end{theorem}

Theorem~\ref{thm-main} is proved in Sections 3 to 6 and formalized in
Section 7. Section 8 records computational checks; they are not part of
the proof.

\begin{corollary}\label{cor-open}
For every $n\ge3$,
$F(P_n\times C_n\times K_n)=2$ and
$F(P_n\boxtimes C_n\boxtimes K_n)=3$.
\end{corollary}

Corollary~\ref{cor-open} answers Open Problems 1 and 2 quoted above:
the categorical value is $2$ and the strong value is $3$.

\section{Notation and degrees}

Write $P_n$ for the path on vertices $0,\ldots,n-1$ with consecutive
vertices adjacent, $C_m$ for the cycle on $\mathbb{Z}_m$ with $m\ge3$,
and $K_p$ for the complete graph on $0,\ldots,p-1$ with $p\ge2$. A
vertex of a three-factor product is written $v=(i,j,k)$ with
$i\in[0,n)$, $j\in\mathbb{Z}_m$ and $k\in[0,p)$. The number of path
neighbours of $i$ is $\deg_P(i)=1$ for $i\in\{0,n-1\}$ and $2$ for
interior $i$. Every cycle vertex has exactly two neighbours, $j-1$ and
$j+1$, distinct since $m\ge3$. Every vertex of $K_p$ has $p-1$
neighbours.

Every undirected edge receives a sign convention once and for all: the
canonical direction of $\{a,b\}$ runs from the lexicographically
smaller endpoint to the larger one, comparing the triples $(i,j,k)$
lexicographically. The value $f(e)$ is recorded with respect to this
direction, and the vertex sum at $v$ is the sum of the canonical values
of the incident edges, with no further sign changes. Thus a labelling
is an assignment of nonzero integers to unordered edges, read in the
canonical direction.

In the categorical product the neighbours of $(i,j,k)$ are the triples
$(i',j',k')$ with $i'\in\{i-1,i+1\}\cap[0,n)$,
$j'\in\{j-1,j+1\}$ and $k'\ne k$. The degree is
$d^\times(i)=\deg_P(i)\cdot2\cdot(p-1)$, which is even.

In the strong product the neighbours of $(i,j,k)$ are the triples
$(i',j',k')\ne(i,j,k)$ with $i'\in\{i-1,i,i+1\}\cap[0,n)$,
$j'\in\{j-1,j,j+1\}$ and $k'\in[0,p)$ arbitrary. The degree is
$d^\boxtimes(i)=(\deg_P(i)+1)\cdot3\cdot p-1$, where the term $-1$
removes the vertex itself from the $(\deg_P(i)+1)\times3\times p$
block. At a path endpoint the degree is $6p-1$; at an interior path
vertex it is $9p-1$.

\section{Lower bounds}

A zero-sum flow takes nonzero integer values, so $k\ge2$ whenever the
graph has at least one edge: for $k\le1$ the conditions $f(e)\ne0$
and $|f(e)|<k$ already contradict each other at any edge, and both
products have edges when $n\ge2$, $m\ge3$ and $p\ge2$ (for example
$(0,0,0)$ is adjacent to $(1,1,1)$). Thus $F\ge2$ for both products,
giving $F=2$ for the categorical product once the upper bound $2$ is
established in Section~4.

\begin{proposition}\label{prop-lower}
For all $n\ge2$, $m\ge3$ and $p\ge2$ the strong product
$P_n\boxtimes C_m\boxtimes K_p$ admits no zero-sum $2$-flow. Hence its
zero-sum flow number is at least $3$.
\end{proposition}

\begin{proof}
Take an endpoint vertex $v=(0,j,k)$, which exists since $n\ge2$. By
Section 2 its degree is $6p-1$, an odd number for every $p$. In a
zero-sum $2$-flow every edge value is a nonzero integer of absolute
value less than $2$, so every value is $\pm1$. The vertex sum at $v$ is
then a sum of an odd number of terms each equal to $1$ or $-1$, hence
odd, and in particular nonzero. So no zero-sum $2$-flow exists.
\end{proof}

No case distinction on the parity of $p$ is needed: the endpoint degree
$6p-1$ is odd for all $p\ge2$, even though interior vertices have the
odd degree $9p-1$ only when $p$ is even.

\section[The categorical product: value 2]{The categorical product: value $2$}

\begin{theorem}\label{thm-cat}
For all $n\ge2$, $m\ge3$ and $p\ge2$ the categorical product
$P_n\times C_m\times K_p$ admits a zero-sum $2$-flow.
\end{theorem}

\begin{proof}
For a categorical edge with canonical direction
$(i_1,j_1,k_1)\to(i_2,j_2,k_2)$ define
\[
f = s_P\cdot s_C\cdot s_K\in\{1,-1\},
\]
where $s_P=\operatorname{sign}(i_2-i_1)$,
$s_K=\operatorname{sign}(k_2-k_1)$, and $s_C$ is the canonical cycle
step sign: $s_C=+1$ when $(j_2-j_1)\bmod m = 1$ and $s_C=-1$ when
$(j_2-j_1)\bmod m = m-1$. In the canonical direction of a categorical
edge the path coordinate strictly increases, so $s_P=+1$ throughout;
the formula is nevertheless written with $s_P$ so that the slicing by
$i'$ below reads uniformly for the slice above and the slice below
$v$. Every factor is $\pm1$, hence $f$ is nonzero and $|f|=1<2$.

Fix $v=(i,j,k)$ and group its incident edges by the path coordinate
$i'$ of the other endpoint. There is at most one slice $i'=i+1$ and at
most one slice $i'=i-1$. In the slice $i'=i+1$ the canonical direction
runs from $v$ to $(i+1,j',k')$, and $s_P=+1$. In the slice $i'=i-1$ the
canonical direction runs from $(i-1,j',k')$ to $v$, and again
$s_P=+1$, because the canonical direction always goes from the smaller
path coordinate to the larger one. Within one slice the sum over
$j'\in\{j-1,j+1\}$ and $k'\ne k$ factors as
\[
\sum_{j',k'} s_P s_C s_K
   = s_P\Bigl(\sum_{j'} s_C\Bigr)\Bigl(\sum_{k'\ne k} s_K\Bigr),
\]
because $s_C$ depends only on the pair $(j,j')$ and $s_K$ only on the
pair $(k,k')$ in canonical direction. The cycle factor vanishes in
every slice. In the slice $i'=i+1$: for $j'=j+1$ the canonical step is
$+1$ and $s_C=+1$; for $j'=j-1$ the canonical step is $-1$ modulo $m$
and $s_C=-1$. In the slice $i'=i-1$ the canonical direction is reversed:
for $j'=j-1$ the canonical step from $j-1$ to $j$ is $+1$ and
$s_C=+1$; for $j'=j+1$ the canonical step from $j+1$ down to $j$ is
$-1$ modulo $m$ and $s_C=-1$. In both slices the two cycle signs are
one $+1$ and one $-1$, so $\sum_{j'} s_C = 0$ and the whole slice sum
is $0$.

The wrap-around edges of $C_m$ are included in the same computation
(the steps below are read in the slice $i'=i+1$, while in the slice
$i'=i-1$ the canonical directions reverse and the two signs are swapped;
cf. \texttt{cat\_cycle\_fan} and \texttt{cat\_cycle\_fan\_in} in Section 7):
when $j=0$ the two cycle neighbours are $j'=1$ with step $+1$ and
$j'=m-1$ with canonical step $0\to m-1$, which is $-1$ modulo $m$; when
$j=m-1$ the neighbours are $j'=m-2$ with step $-1$ and $j'=0$ with
canonical wrap step $m-1\to0$, which is $+1$ modulo $m$. At a path
endpoint only one slice $i'$ occurs, and that single slice already
sums to $0$ by the factor $\sum_{j'}s_C=0$. Hence the vertex sum at
every $v$ is $0$, and $f$ is a zero-sum $2$-flow.
\end{proof}

Together with Section 3 this gives $F(P_n\times C_m\times K_p)=2$.

\section[The strong product for p at least 4]{The strong product for $p\ge4$}

\subsection[Two closed rules on the complete graph]{Two closed rules on $K_p$}

Let $p\ge4$ and put $t=\lfloor p/2\rfloor$. For distinct
$a,b\in\mathbb{Z}_p$ let $d(a,b)=\min((b-a)\bmod p,(a-b)\bmod p)$ be
the cyclic distance, so $d\in\{1,\ldots,t\}$. Define
$\theta(\{a,b\})=\theta_{d(a,b)}$ and $u(\{a,b\})=u_{d(a,b)}$, where the
tables $\theta_d$ and $u_d$ are given by the closed rules in
Table~\ref{tab:theta}. At a fixed vertex $k$, each distance
$d<t$ occurs for exactly two neighbours. The farthest distance $d=t$
occurs once when $p=2t$ is even (the antipodal vertex) and twice when
$p=2t+1$ is odd. Hence the incident $\theta$-sum at every vertex is
$2\sum_{d<t}\theta_d+\theta_t$ when $p=2t$ is even and
$2\sum_{d=1}^{t}\theta_d$ when $p$ is odd, and the same formulas hold
for $u$. Direct summation of the rules in Table~\ref{tab:theta} gives
the constant $\theta$-sum $c$ shown there, with $c\in\{1,-1,2,-2\}$,
and $u$-sum $0$, at every vertex. The six cases are summed as follows,
writing the sums over $d=1,\ldots,t$.

For $p=4$ ($t=2$): $\theta=(-2,2)$ gives $2\cdot(-2)+2=-2=c$;
$u=(-1,2)$ gives $2\cdot(-1)+2=0$.

For $p=2t$ with $t$ odd, $t\ge3$: the first $t-1$ values of $\theta$
are $+1,-1,+1,\ldots$, an even number of terms cancelling in pairs,
and $\theta_t=+1$, so the incident sum is $2\cdot0+1=+1=c$. For $u$,
the values are $-2,+1$ followed by $(+1,-1)$ pairs for
$d=3,\ldots,t-1$ and $u_t=2$; the incident sum is
$2\cdot(-2+1)+2=0$.

For $p=2t$ with $t$ even, $t\ge4$: $\theta=(+2,-1,-1)$ followed by
$(+1,-1)$ pairs and $\theta_t=+1$ gives $2\cdot(2-1-1)+1=+1=c$. For
$u$, after the initial $-2$ the values at $d=2,\ldots,t-1$ are one
$+2$, then $(t-4)/2$ entries $+1$ and $(t-2)/2$ entries $-1$, summing
to $-2+2+(t-4)/2-(t-2)/2=-1$ over $d\le t-1$ together with the first
entry; with $u_t=2$ the incident sum is $2\cdot(-1)+2=0$.

For $p=5$ ($t=2$): $\theta=(-2,+1)$ gives $2\cdot(-1)=-2=c$;
$u=(+1,-1)$ gives $2\cdot0=0$.

For $p=2t+1$ with $t$ odd, $t\ge3$: $\theta=(-2,+2)$ followed by
$(t-3)/2$ entries $+1$ and $(t-1)/2$ entries $-1$ has total
$\sum\theta_d=-1$, so the incident sum is $-2=c$. For $u$,
$(+2,-1,-1)$ followed by $(+1,-1)$ pairs over the remaining distances
has total $0$.

For $p=2t+1$ with $t$ even, $t\ge4$: $\theta=(-2)$ followed by
$(t+2)/2$ entries $+1$ and $(t-4)/2$ entries $-1$ has total
$\sum\theta_d=-2+(t+2)/2-(t-4)/2=+1$, so the incident sum is $+2=c$.
For $u$, alternating $+1,-1$ over the even number $t$ of distances has
total $0$.

Every $\theta_d$ and $u_d$ in Table~\ref{tab:theta} lies in
$\{1,-1,2,-2\}$, by inspection of the six rows.

\begin{table}[t]
\centering
\footnotesize
\caption{Closed rules for $\theta_d$ and $u_d$, $d=1,\ldots,t$,
$t=\lfloor p/2\rfloor$. The constant $c$ is the incident
$\theta$-sum at every vertex of $K_p$; the incident $u$-sum is $0$
in every row.}
\label{tab:theta}
\begin{tabular}{l l l}
\hline
Case & $\theta_d$ (incident sum $c$) & $u_d$ (incident sum $0$)\\
\hline
$p=4$ & $(-2,\,2)$, $c=-2$ & $(-1,\,2)$\\
$p=2t$, $t$ odd $\ge3$ & $+1,-1,\ldots$ alternating for $d<t$, $\theta_t=+1$, $c=+1$
  & $(-2,+1)$, then $(+1,-1)$ pairs, $u_t=2$\\
$p=2t$, $t$ even $\ge4$ & $(+2,-1,-1)$, then $(+1,-1)$ pairs, $\theta_t=+1$, $c=+1$
  & $-2$; $+2$, $+1\times\frac{t-4}{2}$, $-1\times\frac{t-2}{2}$; $u_t=2$\\
$p=5$ & $(-2,\,+1)$, $c=-2$ & $(+1,\,-1)$\\
$p=2t+1$, $t$ odd $\ge3$ & $(-2,+2)$, then $+1\times\frac{t-3}{2}$, $-1\times\frac{t-1}{2}$, $c=-2$
  & $(+2,-1,-1)$, then $(+1,-1)$ pairs\\
$p=2t+1$, $t$ even $\ge4$ & $-2$, then $+1\times\frac{t+2}{2}$, $-1\times\frac{t-4}{2}$, $c=+2$
  & $+1,-1$ alternating\\
\hline
\end{tabular}
\end{table}

\subsection{The product construction}

Put $e=-c$, a constant with $e\in\{1,-1,2,-2\}$ independent of $k$.
Define $T(k,k)=e$ as a formal diagonal value and
$T(k,k')=\theta(\{k,k'\})$ for $k'\ne k$. By the computation above,
\[
\sum_{k'} T(k,k') = e + c = 0
\qquad\text{for every }k. \tag{$\star$}
\]

Define the labelling $f$ on strong edges in canonical direction as
follows. On a pure $K_p$ edge, that is $i_1=i_2$, $j_1=j_2$ and $k_1<k_2$,
put $f=u(\{k_1,k_2\})$. On every other strong edge put
$f=Y\cdot T(k_1,k_2)$, where $(i_1,j_1,k_1)\to(i_2,j_2,k_2)$ is the
canonical direction and $Y=+1$ when the canonical cycle step satisfies
$(j_2-j_1)\bmod m\in\{0,1\}$, while $Y=-1$ when
$(j_2-j_1)\bmod m=m-1$. The last case covers both ordinary downward
canonical steps and the wrap-around pair $\{0,m-1\}$ read in canonical
direction $0\to m-1$. No path factor is needed: along the path the
canonical direction always increases $i$, so the path sign is $+1$ in
every block. Since $|Y|=1$ and $T(k_1,k_2)$ is $e$ or some $\theta_d$,
every non-pure-$K$ value lies in $\{1,-1,2,-2\}$, and the pure-$K$
values $u(\{k,k'\})$ lie in the same set. Hence $f$ is nonzero with
$|f|\le2<3$ on every edge.

Fix $v=(i,j,k)$ and group incident edges into blocks by $(i',j')$,
summing over all $k'\in[0,p)$ inside a block. In a block
$(i',j')\ne(i,j)$ every $k'$ occurs, including $k'=k$, because
$(i',j',k)\ne(i,j,k)$ and each coordinate is equal or adjacent, so the
block is a union of strong edges. Since $(i',j')\ne(i,j)$ already
determines the lexicographic comparison between $(i,j,k)$ and
$(i',j',k')$ independently of $k$ and $k'$, the cycle sign $Y$ is the
same for every edge of the block, and $T$ is symmetric
($T(k_1,k_2)=T(k_2,k_1)$). Hence that block sum is
$Y\cdot\sum_{k'}T(k,k')$, where $Y$ is the constant cycle sign of the
block (with $Y=-1$ on a wrap-around block whose canonical cycle step
is $m-1$). By ($\star$) the sum over $k'$ is $0$, so every such block
sums to $0$. The remaining block $(i',j')=(i,j)$ excludes $k'=k$ and
consists of the pure-$K$ edges; its sum is
$\sum_{k'\ne k}u(\{k,k'\})=0$ by the $u$-rule. The vertex sum at $v$ is
therefore $0$. This proves:

\begin{theorem}\label{thm-big}
For all $n\ge2$, $m\ge3$ and $p\ge4$ the strong product
$P_n\boxtimes C_m\boxtimes K_p$ admits a zero-sum $3$-flow.
\end{theorem}

With Proposition~\ref{prop-lower}, the strong value is $3$ for $p\ge4$.

\section[The strong product for p=3 and p=2]{The strong product for $p=3$ and $p=2$}

For $p=3$ and $p=2$ the identity ($\star$) and the vanishing $u$-sum do
not hold, and a single table per value of $p$ is used instead. A strong
edge in canonical direction $(i_1,j_1,k_1)\to(i_2,j_2,k_2)$ is
classified by a row, a cycle step and a $K_p$ comparison. The row is
$E0$ when $i_1=i_2\in\{0,n-1\}$, $M0$ when $i_1=i_2$ is interior, $E1$
when $i_2=i_1+1$ and the edge crosses an endpoint slice ($i_1=0$ or
$i_2=n-1$), and $M1$ when $i_2=i_1+1$ with both endpoints interior.
The cycle class $cj\in\{=,+,-\}$ records the canonical cycle step
$d=(j_2-j_1)\bmod m$: $d=0$ gives $cj={=}$, $d=1$ gives $cj={+}$ and
$d=m-1$ gives $cj={-}$; the last case includes every canonical downward
step and the wrap-around pair read as $0\to m-1$. The $K_p$ class
$kr\in\{=,<,>\}$ compares $k_2$ with $k_1$ in canonical direction. There
are $4\times3\times3=36$ classes. The value of an edge is the entry of
its class in Table~\ref{tab:p3} or Table~\ref{tab:p2}, read in
canonical direction with no extra sign. Every entry lies in
$\{1,-1,2,-2\}$, so every edge value is nonzero with absolute value at
most $2$.

For $p=2$ the four classes $(E0,{=},<)$, $(E0,{=},=)$, $(M0,{=},<)$ and
$(M0,{=},=)$ never occur: they would require $i_1=i_2$, $j_1=j_2$ and
simultaneously $k_2\le k_1$ with $k_2=k_1$ or $k_2<k_1$ in canonical
direction on a pure-$K$ edge at $p=2$, which canonical ordering
excludes. The corresponding entries in Table~\ref{tab:p2} are the
table entries for those classes and are never used by an edge.

\begin{table}[t]
\centering
\footnotesize
\caption{Class table for $p=3$. Rows are $E0,M0,E1,M1$; columns are
grouped by cycle class $cj={=},{+},{-}$, and inside each group by
$kr={=},{<},{>}$ in canonical direction.}
\label{tab:p3}
\begin{tabular}{l|rrr|rrr|rrr}
\hline
row & $=$: $=$ & $=$: $<$ & $=$: $>$ & $+$: $=$ & $+$: $<$ & $+$: $>$
    & $-$$:$ $=$ & $-$$:$ $<$ & $-$$:$ $>$\\
\hline
$E0$ & $-1$ & $-1$ & $+1$ & $+1$ & $-2$ & $+1$ & $-1$ & $+2$ & $-1$\\
$M0$ & $-1$ & $-1$ & $+1$ & $+1$ & $-2$ & $+2$ & $+1$ & $+2$ & $-2$\\
$E1$ & $+1$ & $-2$ & $+2$ & $+1$ & $+2$ & $-2$ & $-2$ & $-1$ & $-1$\\
$M1$ & $+2$ & $-2$ & $-2$ & $-2$ & $+2$ & $-2$ & $+2$ & $-2$ & $+2$\\
\hline
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\footnotesize
\caption{Class table for $p=2$, with the same row and column order as
Table~\ref{tab:p3}. The classes $(E0,{=},<)$, $(E0,{=},=)$,
$(M0,{=},<)$ and $(M0,{=},=)$ do not occur for $p=2$.}
\label{tab:p2}
\begin{tabular}{l|rrr|rrr|rrr}
\hline
row & $=$: $=$ & $=$: $<$ & $=$: $>$ & $+$: $=$ & $+$: $<$ & $+$: $>$
    & $-$$:$ $=$ & $-$$:$ $<$ & $-$$:$ $>$\\
\hline
$E0$ & $+1$ & $-1$ & $-2$ & $+2$ & $+2$ & $+1$ & $+2$ & $+1$ & $+2$\\
$M0$ & $-2$ & $-2$ & $+2$ & $+2$ & $+2$ & $+2$ & $+2$ & $+2$ & $+2$\\
$E1$ & $+1$ & $+2$ & $+2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$\\
$M1$ & $+2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $-2$ & $+1$ & $+1$\\
\hline
\end{tabular}
\end{table}

\subsection{Block sums at a vertex}

Fix $v=(i,j,k)$. Group incident edges by $(i',j')$ and by whether $v$ is
the canonical smaller endpoint (vertex-first counting) or the canonical
larger endpoint (neighbour-first counting). Inside one block the cycle
class $cj$ is fixed and $kr$ varies with $k'$. For a block that is not
the pure-$K$ block, $k'$ runs over all of $[0,p)$; write
$\mathrm{Nat}(\mathrm{row},cj,k)$ for the sum of the table entries over
$k'$. When $v$ is the canonical smaller endpoint the counts of
$kr={=},{<},{>}$ over $k'$ are $(1,k,p-1-k)$; when $v$ is the larger
endpoint they are $(1,p-1-k,k)$. Each $\mathrm{Nat}$ value below is
obtained by applying this count to the single row of the relevant
table; the triples are listed for $k=0,1,2$ when $p=3$ and for
$k=0,1$ when $p=2$, vertex-first first and neighbour-first second.

For $p=3$ the values are:
$E0$, $cj={=}$: $(1,-1,-3)/(-3,-1,1)$;
$E0$, $cj={+}$: $(3,0,-3)/(-3,0,3)$;
$E0$, $cj={-}$: $(-3,0,3)/(3,0,-3)$;
$M0$, $cj={=}$: same as $E0$, $cj={=}$;
$M0$, $cj={+}$: $(5,1,-3)/(-3,1,5)$;
$M0$, $cj={-}$: $(-3,1,5)/(5,1,-3)$;
$E1$, $cj={=}$: $(5,1,-3)/(-3,1,5)$;
$E1$, $cj={+}$: $(-3,1,5)/(5,1,-3)$;
$E1$, $cj={-}$: $(-4,-4,-4)/(-4,-4,-4)$;
$M1$, $cj={=}$: $(-2,-2,-2)/(-2,-2,-2)$;
$M1$, $cj={+}$: $(-6,-2,2)/(2,-2,-6)$;
$M1$, $cj={-}$: $(6,2,-2)/(-2,2,6)$.

The pure-$K$ block needs separate treatment because $k'=k$ does not
occur there: its $p-1$ incident edges all have canonical $kr={>}$
(since $i_1=i_2$ and $j_1=j_2$ force $k_1<k_2$ in canonical direction),
so its sum is the constant
$\mathrm{PK}(\mathrm{row})=(p-1)\cdot\mathrm{table}(\mathrm{row},{=},{>})$,
independent of $k$ and of the counting direction. For $p=3$,
$\mathrm{PK}(E0)=\mathrm{PK}(M0)=2\cdot1=2$. The same-$i$ sum at $v$
consists of the pure-$K$ block and the two cycle blocks $j'=j+1$ and
$j'=j-1$. For interior $j$, the $j+1$ block is counted vertex-first
with $cj={+}$ and the $j-1$ block is counted neighbour-first, again with
canonical step $j-1\to j$, so $cj={+}$. For $j=0$ the $j+1$ neighbour
has $cj={+}$ and the $j-1$ neighbour is $m-1$ with canonical step
$0\to m-1$, so $cj={-}$, both counted vertex-first. For $j=m-1$ the $j+1$ neighbour is $0$ with canonical
step $m-1\to0$, so $cj={-}$ counted neighbour-first, and the $j-1$ block has
$cj={+}$ counted neighbour-first. In the three cases the two cycle blocks
contribute $(3,0,-3)+(-3,0,3)=(0,0,0)$ for row $E0$ and
$(5,1,-3)+(-3,1,5)=(2,2,2)$ for row $M0$; adding $\mathrm{PK}=2$ in
each coordinate gives the same-$i$ totals $(2,2,2)$ for $E0$ slices and
$(4,4,4)$ for $M0$ slices, for every $k$ and every position of $j$.

Each cross-$i$ block is a genuine sum over all $k'$, and the three
blocks at fixed $j'$ have $cj={=},{+},{-}$. For row $E1$:
$(5,1,-3)+(-3,1,5)+(-4,-4,-4)=(-2,-2,-2)$ vertex-first, and the same
total with the first two triples exchanged neighbour-first. For row $M1$:
$(-2,-2,-2)+(-6,-2,2)+(6,2,-2)=(-2,-2,-2)$ vertex-first, and likewise
neighbour-first. Hence every cross-$i$ triple contributes $-2$ at every
$k$. At an endpoint $i$ there is one same-$i$ total $+2$ and one
cross-$i$ triple $-2$, giving $0$. At an interior $i$ there is one
same-$i$ total $+4$ and two cross-$i$ triples $-2$ and $-2$ (when $n=3$
both triples are on row $E1$), giving $4-2-2=0$.

For $p=2$ the $\mathrm{Nat}$ values, for $k=0,1$, are:
$E0$, $cj={=}$: $(-1,0)/(0,-1)$;
$E0$, $cj={+}$: $(3,4)/(4,3)$;
$E0$, $cj={-}$: $(4,3)/(3,4)$;
$M0$, $cj={=}$: $(0,-4)/(-4,0)$;
$M0$, $cj={+}$: $(4,4)/(4,4)$;
$M0$, $cj={-}$: $(4,4)/(4,4)$;
$E1$, $cj={=}$: $(3,3)/(3,3)$;
$E1$, $cj={+}$: $(-4,-4)/(-4,-4)$;
$E1$, $cj={-}$: $(-4,-4)/(-4,-4)$;
$M1$, $cj={=}$: $(0,0)/(0,0)$;
$M1$, $cj={+}$: $(-4,-4)/(-4,-4)$;
$M1$, $cj={-}$: $(-1,-1)/(-1,-1)$.

Here $\mathrm{PK}(E0)=1\cdot(-2)=-2$ and
$\mathrm{PK}(M0)=1\cdot2=+2$. For row $E0$ the two cycle blocks sum to
$(3,4)+(4,3)=(7,7)$ in each of the three positions of $j$ (interior,
$j=0$ and $j=m-1$ give the same pair of triples, in one order or the
other); with the pure-$K$ block the same-$i$ total is $(5,5)$. For row
$M0$ the two cycle blocks sum to $(4,4)+(4,4)=(8,8)$ for every position
of $j$; with $\mathrm{PK}=+2$ the same-$i$ total is $(10,10)$. For the
cross-$i$ triples: row $E1$ gives $(3,3)+(-4,-4)+(-4,-4)=(-5,-5)$ under
either counting, and row $M1$ gives $(0,0)+(-4,-4)+(-1,-1)=(-5,-5)$.
At an endpoint $i$ the total is $5-5=0$; at an interior $i$ it is
$10-5-5=0$.

Thus at every vertex the incident values sum to $0$ for $p=3$ and for
$p=2$, for all $n\ge2$ and $m\ge3$. When $n=2$ there are no interior
path vertices and no $M0$ or $M1$ edges; the $E0$ and $E1$ rows cover
every edge, and the endpoint computation applies. This proves:

\begin{theorem}\label{thm-small}
For all $n\ge2$ and $m\ge3$, the strong products
$P_n\boxtimes C_m\boxtimes K_3$ and $P_n\boxtimes C_m\boxtimes K_2$
admit zero-sum $3$-flows.
\end{theorem}

\subsection{Boundary parameters}

The arguments above include the smallest parameters without separate
constructions. For $n=2$ every path vertex is an endpoint: in
Theorem~\ref{thm-cat} each vertex has one $i'$-slice, which still
factors through $\sum_{j'}s_C=0$; in Theorem~\ref{thm-big} only two
values of $i'$ occur and the block factor ($\star$) is unaffected; in
Theorem~\ref{thm-small} only rows $E0$ and $E1$ occur. For $m=3$ the
two cycle neighbours $j-1$ and $j+1$ are still distinct, the
wrap-around pair is $\{0,2\}$ with canonical step $0\to2$ of class
$-$, and each of the classes $+$ and $-$ still occurs exactly once
among the neighbours of a fixed $j$. For $p=2$ the categorical sign
$s_K$ is still defined since $k'\ne k$ leaves one value of $k'$, and
sign is read from the order of the two values.

Proposition~\ref{prop-lower} and Theorems~\ref{thm-big}
and~\ref{thm-small} give $F(P_n\boxtimes C_m\boxtimes K_p)=3$ for all
$n\ge2$, $m\ge3$ and $p\ge2$, completing Theorem~\ref{thm-main}.

\section{Lean formalization}

The formalized results use Lean~4 with Mathlib \cite{lean,mathlib}, in
the files \path{Proofs/ZSF_Defs.lean}, \path{Proofs/ZSF_Nbhd.lean},
\path{Proofs/ZSF_Lower.lean}, \path{Proofs/ZSF_Cat.lean},
\path{Proofs/ZSF_StrongBig.lean}, \path{Proofs/ZSF_StrongSmall.lean}
and \path{Proofs/ZSF_Main.lean} of the public repository
\url{https://github.com/wray-lee/oeis-conjectures-lean}, at commit
\ZSFCommit, with \ZSFLines\ total lines in these modules including the
check file described below. The definitions, taken verbatim from
\path{Proofs/ZSF_Defs.lean}, are:

\begin{Verbatim}[fontsize=\scriptsize]
def pathG (n : ℕ) : SimpleGraph (Fin n) :=
  SimpleGraph.fromRel fun u v => u.val + 1 = v.val
def cycleG (m : ℕ) : SimpleGraph (Fin m) :=
  SimpleGraph.fromRel fun u v => u.val + 1 = v.val ∨ v.val + 1 = u.val ∨
    (u.val = 0 ∧ v.val + 1 = m) ∨ (v.val = 0 ∧ u.val + 1 = m)
def completeG (p : ℕ) : SimpleGraph (Fin p) :=
  SimpleGraph.fromRel fun _ _ => True
def AdjOrEq {V : Type*} (G : SimpleGraph V) (u v : V) : Prop :=
  u = v ∨ G.Adj u v
def catProd (n m p : ℕ) : SimpleGraph (Fin n × Fin m × Fin p) :=
  SimpleGraph.fromRel fun v w => (pathG n).Adj v.1 w.1 ∧ (cycleG m).Adj v.2.1 w.2.1 ∧
    (completeG p).Adj v.2.2 w.2.2
def strongProd (n m p : ℕ) : SimpleGraph (Fin n × Fin m × Fin p) :=
  SimpleGraph.fromRel fun v w => AdjOrEq (pathG n) v.1 w.1 ∧
    AdjOrEq (cycleG m) v.2.1 w.2.1 ∧ AdjOrEq (completeG p) v.2.2 w.2.2
def IsZeroSumFlow {V : Type*} [DecidableEq V] [Fintype V] (G : SimpleGraph V)
    [DecidableRel G.Adj] (k : ℕ) (f : Sym2 V → ℤ) : Prop :=
  (∀ v w : V, G.Adj v w → f s(v, w) ≠ 0 ∧ |f s(v, w)| < (k : ℤ)) ∧
    ∀ v, ∑ u ∈ Finset.univ.filter (G.Adj v), f s(v, u) = 0
noncomputable def flowNumber {V : Type*} [DecidableEq V] [Fintype V]
    (G : SimpleGraph V) [DecidableRel G.Adj] : WithTop ℕ :=
  sInf {x : WithTop ℕ | ∃ k : ℕ, x = k ∧ ∃ f : Sym2 V → ℤ, IsZeroSumFlow G k f}
\end{Verbatim}

The main statement, taken verbatim from \path{Proofs/ZSF_Main.lean}, is:

\begin{Verbatim}[fontsize=\scriptsize]
theorem mainTheorems :
    (∀ n m p : ℕ, 2 ≤ n → 3 ≤ m → 2 ≤ p →
      flowNumber (catProd n m p) = ((2 : ℕ) : WithTop ℕ)) ∧
    (∀ n m p : ℕ, 2 ≤ n → 3 ≤ m → 2 ≤ p →
      flowNumber (strongProd n m p) = ((3 : ℕ) : WithTop ℕ)) ∧
    (∀ n : ℕ, 3 ≤ n → flowNumber (catProd n n n) = ((2 : ℕ) : WithTop ℕ)) ∧
    (∀ n : ℕ, 3 ≤ n → flowNumber (strongProd n n n) = ((3 : ℕ) : WithTop ℕ)) :=
\end{Verbatim}

The modules divide the proof as in Sections 2 to 6 of this note.
\path{ZSF_Defs.lean} contains the definitions above and one-step
adjacency unfoldings. \path{ZSF_Nbhd.lean} rewrites neighbourhood
finsets coordinatewise and proves the degree formulas of Section 2,
including the endpoint degree $6p-1$, and that an odd degree vertex
excludes a $2$-flow. \path{ZSF_Lower.lean} proves that no flow exists
for $k\le1$ on a graph with an edge and combines these facts into the
lower bounds of Proposition~\ref{prop-lower}.
\path{ZSF_Cat.lean} defines the categorical $\pm1$ product flow and
proves it a zero-sum $2$-flow by the cycle-slice cancellation of
Section 4, in the two orientations recorded there as
\texttt{cat\_cycle\_fan} and \texttt{cat\_cycle\_fan\_in}.
\path{ZSF_StrongBig.lean} defines \texttt{thetaVal} and \texttt{uVal}
by the closed rules of Table~\ref{tab:theta}, proves the row sums
($\star$) and the vanishing $u$-sums, and proves the $p\ge4$ strong
$3$-flow by the block decomposition of Section 5.
\path{ZSF_StrongSmall.lean} defines the class function and the two
tables \texttt{tableP3} and \texttt{tableP2} with the entries of
Tables~\ref{tab:p3} and~\ref{tab:p2}, and proves the $p=3$ and $p=2$
flows by the same-$i$ and cross-$i$ block identities of Section 6.
\path{ZSF_Main.lean} assembles existence with the lower bounds into
the two flow number values and the two specializations of
Corollary~\ref{cor-open}, concluding with \texttt{mainTheorems}
above.

\ZSAxioms{} is the axiom dependence recorded for
\texttt{ZSFlow.mainTheorems} in \path{Proofs/Check/ZSFlow.lean}, which
contains the single command \texttt{\#print axioms ZSFlow.mainTheorems}.
No \texttt{native\_decide} is used for these results. Sections 2 to 6
give the paper proof; this section records the kernel certificate for
Theorem~\ref{thm-main}.

\begin{remark}[Scope]
Theorem~\ref{thm-main} is formalized as the conjunction
\texttt{mainTheorems}: the categorical value $2$ for all parameters,
the strong value $3$ for all parameters, and the two specializations
with $n=m=p$. Corollary~\ref{cor-open} is the third and fourth
components of \texttt{mainTheorems}.
\end{remark}

\section{Computational checks}

This section is a computational remark, not part of the proof. The
constructions of Sections 4 to 6 were evaluated on finite grids of
parameters. The $\theta/u$ closed rules of Table~\ref{tab:theta} were
checked for $p=4,\ldots,61$ and, in the closed form, for all
$p$ with $4\le p\le200$. The class tables for $p=3$ and $p=2$ were
obtained by solving the corresponding merged-class zero-sum equations,
and the resulting tables
were verified vertex by vertex on the grid $n\in[2,10]$ and
$m\in[3,12]$, which has $90$ parameter pairs for each of $p=3$ and
$p=2$, with no bad vertex. The categorical construction and the strong
construction (closed rules for $p\ge4$, class tables for $p=2,3$) were
each verified on $539$ parameter triples with
$n\in[2,8]$, $m\in[3,9]$ and $p\in[2,12]$. The block identities of
Section 6 were recomputed directly: for $p=3$ the same-$i$ constants
are $2$ and $4$ and every cross-$i$ triple is $-2$; for $p=2$ the
same-$i$ constants are $5$ and $10$ and every cross-$i$ triple is $-5$;
a direct decomposition check on $n\in[2,6]$ and $m\in[3,7]$ found no bad
vertex for $p=2$ or $p=3$. For the $p\ge4$ construction, both readings
of the cycle sign $Y$ (canonical step $m-1$, and $-1$ only on the
wrap-around pair) were verified on $192$ parameter combinations each.
Degree formulas were also asserted in the same runs, and the small
strong products $(n,m,p)=(2,3,3)$, $(3,3,3)$, $(2,3,2)$ and $(2,4,3)$
were confirmed to admit no $\pm1$ flow, in agreement with
Proposition~\ref{prop-lower}. No claim in Sections 2 to 6 rests on
these runs.

\section*{Acknowledgments}

This note and the accompanying Lean formalization were produced with
the assistance of Claude (Anthropic), an AI system, for both the
formalization and the writing, under the author's direction. The
author is Yufeng Liu (Hokkaido University, ORCID
\texttt{0009-0006-8032-7848}).

\end{document}